\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfgentounicode
\input{glyphtounicode}\pdfgentounicode=1
\fi
\hypersetup{pdftitle={Mean exceedance for Bernoulli sums with one exceptional weight},pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Prb}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\suppfile}[1]{\nolinkurl{#1}}
\PaperTitle{Mean exceedance for Bernoulli sums with one exceptional weight}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{30 October 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Let $B_0,\ldots,B_n$ be independent Bernoulli variables with common
parameter $p$. For $a\ge0$, $b>0$ and $a+nb=1$, we give a proof that
$\Prb[aB_0+b(B_1+\cdots+B_n)\ge p]\ge p$ whenever $0\le p\le1/3$.
Thus the mean-exceedance conjecture of Milojevi\'c and Sudakov holds
for every finite number of coordinates when all but one weight are equal.
The proof reduces the problem to a binomial tail comparison at a
capacity threshold. A reflected-mass product estimate handles large
integer exceptional weights; a weaker estimate handles the remaining
three-unit case. Classical binomial bounds and an exact splitting
identity settle the smaller cases.
\end{abstract}
\PaperAssuranceStatus{The principal theorem and its supporting analytic
arguments have candidate status under AIM-R v2.6 Accepted~\cite{aimr}.
They have written proofs and participating AI examination, with exact
finite checks at the scope described below; the established-status
threshold has not been met.}

\section{Introduction and main result}

For positive weights $w_i$ summing to one and independent
$B_i\sim\operatorname{Bernoulli}(p)$, Milojevi\'c and Sudakov~\cite{ms}
conjecture that
\[
  \Prb\!\left[\sum_i w_iB_i\ge p\right]\ge p,
  \qquad 0\le p\le\tfrac13.
\]
We establish this inequality for the family with at most one
exceptional weight. The exceptional weight can be either larger or
smaller than each of the equal weights.

\begin{theorem}\label{thm:main}
Let $n\ge1$, $a\ge0$ and $b>0$ satisfy $a+nb=1$. If
$B_0,\ldots,B_n$ are independent Bernoulli$(p)$ variables, then
\begin{equation}\label{eq:main}
  \Prb\!\left[aB_0+b\sum_{i=1}^n B_i\ge p\right]\ge p
  \qquad (0\le p\le\tfrac13).
\end{equation}
\end{theorem}

The theorem is an arbitrary-support result for a restricted weight
shape. It complements the sharp $3/256$ surplus for arbitrary weight
vectors with at most seven terms~\cite{seven}. It supplies neither
that uniform surplus nor a result for general two-valued vectors
with several exceptional coordinates.

Our intended reader has a working knowledge of elementary probability
and binomial distributions. The argument has two parts. First, fix the
subsets whose weight is at most the bias. Symmetry replaces the real
weight ratio by an integer exceptional weight at the capacity of this
fixed family, and a classical monotone-event inequality propagates the
bound to larger biases. Second, compare two separated binomial tails.
The main point is to compare products of adjacent masses across
symmetric windows. Direct domination works from four exceptional
units onward. With three units, a weaker comparison is used, and
$1-p\ge2p$ absorbs the resulting constant.

Related weighted-tail optimization is studied by Fokkink, Meester and
Pelekis~\cite{fmp}. Complementing all bits turns our desired inequality
into the strict diagonal bound
$\Prb_q[\sum_iw_iB_i>q]\le q$, where $q=1-p\ge2/3$.
In the published version, their Proposition~4.5 gives the strict bound
$\Prb_p[\sum_iw_iB_i>p]\ge p$ for \emph{every} weight vector at
$p=1/m$ for integers $m\ge4$, by complementation. Their Theorem~4.4
also gives the non-strict bound at $p=1/m$ for integers $m\ge3$,
by a threshold limit.
These results allow finite or countable nonnegative weight vectors
summing to one. They do not by themselves supply the fixed-event
bound at an arbitrary capacity used in our argument, so they do not
yield the whole interval in Theorem~\ref{thm:main} by this route.
Our equal-weight input is a consequence of Doerr's binomial bounds
\cite{doerr}. The reflected comparisons are in the classical spirit
of binomial tail inequalities; no general novelty claim is made for
the product estimate itself. The bounded source assessment and its
exact inspected scope are recorded in the support.
The original Perrin--Redside article~\cite{pr} could not be inspected;
this related-literature coverage limitation is documented in the
support, and priority is not certified.

The range can also be described without restricting attention to an
initial interval of biases.
\begin{corollary}\label{cor:range}
The biases $p\in[0,1]$ for which \eqref{eq:main} holds for every
admissible $n,a,b$ are exactly
\[
  [0,\tfrac13]\ \cup\ \{\tfrac12,1\}.
\]
\end{corollary}
\begin{proof}
At $p=1/2$, complementing all bits exchanges a weighted sum below
$1/2$ with one above $1/2$, so the non-strict upper tail is at least
$1/2$. The endpoints $p=0,1$ are immediate. The equal-weight
counterexamples outside this set are inherited from~\cite[Proposition~7]{ms}:
with three weights $1/3$ and $1/3<p<1/2$, the upper-tail probability
is $3p^2-2p^3$, whose difference from $p$ is
$p(1-p)(2p-1)<0$. With two weights $1/2$ and $1/2<p<1$, it is
$p^2<p$. Both vectors belong to our class. The remaining sufficiency
is Theorem~\ref{thm:main}.
\end{proof}

\section{From real weights to a binomial endpoint}

For a fixed increasing family $\mathcal A$ of subsets of a finite
coordinate set, let $h(x)=\Prb_x[S\in\mathcal A]$, where every
coordinate belongs to $S$ independently with probability $x$.
We use the following classical reliability principle~\cite{moore}.

\begin{lemma}[Monotone propagation]\label{lem:propagation}
If $0<t\le x<1$ and $h(t)\ge t$, then $h(x)\ge x$.
\end{lemma}
\begin{proof}
Constant families are immediate. Otherwise $0<h(x)<1$ on $(0,1)$.
For the Boolean indicator $f$ of $\mathcal A$, variance tensorization
gives
\[
 h(x)(1-h(x))=\Var_x(f)
 \le \sum_i\E_x[\Var(f\mid\text{all coordinates except }i)]
 =x(1-x)h'(x).
\]
The last equality follows by conditioning on all other coordinates:
each coordinate contributes its probability of being pivotal, and
the sum of these probabilities is the derivative of $h$. Variance
tensorization follows by induction from total variance and conditional
Jensen's inequality. Consequently
\[
 \frac{d}{dx}\left(\log\frac{h(x)}{1-h(x)}
                 -\log\frac{x}{1-x}\right)\ge0.
\]
Integration from $t$ to $x$ proves the claim.
\end{proof}

It suffices to prove the strict inequality
\begin{equation}\label{eq:strict}
 \Prb_p\!\left[aB_0+b\sum_{i=1}^nB_i>p\right]\ge p
 \quad\text{for }0<p<1/3.
\end{equation}
Indeed, this implies the non-strict claim at these biases. At $p=1/3$,
let $\mathcal U$ be the fixed family of subsets with weight at least
$1/3$. There are finitely many subset sums. Hence for $x<1/3$
sufficiently close to $1/3$, the event of weight strictly greater
than $x$ is exactly $\mathcal U$. The polynomial
$\Prb_x[\mathcal U]$ is continuous, so taking $x\uparrow1/3$ in
\eqref{eq:strict} gives the desired endpoint. The case $p=0$ is trivial.

Fix an original bias $0<\alpha<1/3$. If $a>\alpha$ or $b>\alpha$,
the success of one such coordinate already implies strict exceedance
with probability $\alpha$. Thus assume $a\le\alpha$ and $b\le\alpha$, and put
\[
 r=\left\lfloor\frac\alpha b\right\rfloor,
 \qquad s=\left\lfloor\frac{\alpha-a}{b}\right\rfloor.
\]
We have $1\le r<n$ and $0\le s\le r$: if $nb\le\alpha$, then
$a=1-nb\ge1-\alpha>\alpha$, contradicting the current case. The losing
subsets form the downset
\[
 \mathcal D_{n,r,s}
 =\{S:0\notin S,\ |S|\le r\}
  \ \cup\ \{S:0\in S,\ |S\setminus\{0\}|\le s\}.
\]

For any downset $\mathcal D$, define its capacity to be
\[
 t(\mathcal D)=\min_{v_i\ge0,\ \sum_i v_i=1}
                    \max_{S\in\mathcal D}\sum_{i\in S}v_i.
\]
For this symmetric downset the value is elementary.
\begin{lemma}[Symmetric capacity]\label{lem:capacity}
For $1\le r<n$ and $0\le s\le r$, writing $d=r-s$, one has
\[
 t(\mathcal D_{n,r,s})=\frac r{n+d}.
\]
An optimal vector has exceptional weight $d/(n+d)$ and all other
weights $1/(n+d)$.
\end{lemma}
\begin{proof}
The objective is convex and invariant under permutations of the
$n$ ordinary coordinates. Averaging any vector over those permutations
cannot increase it. With common ordinary weight $v\in[0,1/n]$, the
objective is
\[
 \max\{rv,\ 1-(n-s)v\}.
\]
The first term increases and the second decreases. They meet at
$v=1/(n+r-s)$, where their common value is $r/(n+r-s)$.
\end{proof}

Every losing subset has original weight at most $\alpha$, so the
original vector is feasible in the minimax with objective at most
$\alpha$. Hence $t:=r/(n+d)\le\alpha<1/3$, and $t>0$ because $r\ge1$.
In particular,
\begin{equation}\label{eq:domain}
 r\ge1,\quad 0\le s\le r,\quad d=r-s,\quad n\ge2r+s+1.
\end{equation}
For the increasing family $\mathcal D_{n,r,s}^{\,c}$, let $h$ be its
bias polynomial. At bias $t$, with $X\sim\Bin(n,t)$,
\[
 h(t)=(1-t)\Prb[X\ge r+1]+t\Prb[X\ge s+1].
\]
Thus $h(t)\ge t$ is precisely the following endpoint inequality.
In this proposition and its proof, $p=r/(n+d)$ is the capacity bias,
while $\alpha$ remains the original bias. The splitting and reflection
lemmas explicitly allow a general bias $p$.
\begin{proposition}[Binomial endpoint]\label{prop:endpoint}
Under \eqref{eq:domain}, put $p=r/(n+d)$, $q=1-p$, and
$X\sim\Bin(n,p)$. Then
\begin{equation}\label{eq:endpoint}
 q\Prb[X\ge r+1]\ge p\Prb[X\le s].
\end{equation}
\end{proposition}
Once this proposition is proved, Lemma~\ref{lem:propagation} gives
$h(\alpha)\ge\alpha$ at the original bias. Its increasing event is exactly
strict exceedance for the original weights. This proves
Theorem~\ref{thm:main}, subject to Proposition~\ref{prop:endpoint}.
Notice that the propagation always starts at a positive capacity;
the singleton-winning cases were removed beforehand.

\section{The endpoint comparison}

We prove Proposition~\ref{prop:endpoint} by the exhaustive split
$d=0,1,2,3$ or $d\ge4$. The first two cases are equal-weight
inequalities; the next is a splitting identity. The reflected-mass
estimate then treats all larger $d$, with a weaker constant when $d=3$.

\subsection{Equal weights and a two-unit exceptional weight}

\begin{lemma}[Equal-weight input]\label{lem:equal}
For integers $k\ge1$ and $N\ge3k+1$,
\begin{equation}\label{eq:equal}
 \Prb[\Bin(N,k/N)>k]\ge k/N.
\end{equation}
\end{lemma}
\begin{proof}
We use two results of Doerr~\cite[Lemma~8 and Theorem~10]{doerr}.
For $1/N\le u<1$ and $k=\lfloor Nu\rfloor$ with $1\le k<N$,
Lemma~8 states
\[
 \Prb[\Bin(N,u)>Nu]
  >\frac12-\sqrt{\frac{N}{2\pi k(N-k)}}.
\]
Theorem~10 gives $\Prb[\Bin(N,u)>Nu]\ge1/4$ when
$\log(4/3)/N\le u<1$.
For $k\ge9$, $u=k/N$ and $N-k>2N/3$, the first bound yields
\[
 \Prb[\Bin(N,k/N)>k]
 >\frac12-\sqrt{\frac3{4\pi k}}
 \ge\frac12-\sqrt{\frac1{12\pi}}
 >\frac13>\frac kN,
\]
where the penultimate inequality follows from $\pi>3$.
For $1\le k\le8$ and $N\ge4k$, the second bound gives
$1/4\ge k/N$, since $k\ge1>\log(4/3)$. The remaining 28 pairs
are checked by the exact integer comparisons in Appendix~\ref{app:small}.
\end{proof}

If $d=0$, the endpoint event is the strict tail of
$\Bin(n,p)$ at its mean $r$; if $d=1$, it is the corresponding tail
of $\Bin(n+1,p)$. In both cases \eqref{eq:domain} gives
$n+d\ge3r+1$, so Lemma~\ref{lem:equal} proves the proposition.

For $d\ge2$ and an integer threshold $r$, write
\[
 J(d,n)=q\Prb[\Bin(n,p)>r]+p\Prb[\Bin(n,p)>r-d].
\]
This is the strict tail for a block of weight $d$ and $n$ unit
weights; the bias $p$ and threshold $r$ stay fixed in the next identity.
\begin{lemma}[Splitting identity]\label{lem:splitting}
For $d\ge2$ and $X\sim\Bin(n,p)$,
\[
 J(d,n)-J(d-1,n+1)
   =pq\bigl(\Prb[X=r-d+1]-\Prb[X=r]\bigr).
\]
\end{lemma}
\begin{proof}
Conditioning on the additional unit coordinate gives
\begin{align*}
 J(d-1,n+1)={}&q^2\Prb[X>r]+pq\Prb[X>r-1]\\
              &+pq\Prb[X>r-d+1]+p^2\Prb[X>r-d].
\end{align*}
Subtracting from $J(d,n)$ proves the identity.
\end{proof}
When $d=2$ and $p=r/(n+2)$,
\[
 \frac{\Prb[X=r]}{\Prb[X=r-1]}
  =\frac{n-r+1}{r}\frac p q
  =\frac{n-r+1}{n-r+2}<1.
\]
Therefore
$J(2,n)\ge J(1,n+1)=\Prb[\Bin(n+2,p)>r]\ge p$
by Lemma~\ref{lem:equal}. Since $s=r-2$, this is equivalent to
\eqref{eq:endpoint}. The splitting identity also explains why an
unrestricted merging argument is unavailable: its sign depends on
the two displayed masses.

\subsection{Reflection across a symmetric window}

\begin{lemma}[Reflected binomial masses]\label{lem:reflection}
Let $X\sim\Bin(n,p)$, $0<p<1$, and let $0\le i<j\le n$ satisfy
$n>i+j$. Put $c=(i+j+1)/2$ and
$\phi_c=(p/q)(n+1-c)/c$. Then
\begin{equation}\label{eq:reflection}
 \frac{\Prb[X=j]}{\Prb[X=i]}\ge\phi_c^{\,j-i}.
\end{equation}
\end{lemma}
\begin{proof}
For integer $m$ in the window $i+1,\ldots,j$, let
$\phi_m=(p/q)(n+1-m)/m$ be the adjacent-mass ratio. Pair $m$
with $m'=2c-m$ in that same window. With
$A=(n+1)(n+1-2c)>0$,
\[
 \phi_m\phi_{m'}
 =\left(\frac p q\right)^2\left(1+\frac A{mm'}\right)
 \ge\left(\frac p q\right)^2\left(1+\frac A{c^2}\right)
 =\phi_c^2,
\]
because $mm'\le c^2$. If the window has odd size, the unpaired
middle factor is $\phi_c$. Multiplying all factors gives
\eqref{eq:reflection}.
\end{proof}

For $d\ge3$ in \eqref{eq:domain}, pair the masses at
\begin{equation}\label{eq:pairedindices}
 i=r-d-u,\qquad j=r+1+u,\qquad 0\le u\le r-d=s.
\end{equation}
These are valid indices, since $j\le2r-d+1<n$, and their common
window center is $c=r-d/2+1$. Moreover $n>i+j=2r-d+1$.
At $p=r/(n+d)$, direct algebra gives
\begin{equation}\label{eq:centralratio}
 \phi_c\ge1
 \quad\Longleftrightarrow\quad
 (d-2)(n+d)\ge2r(d-1)
 \quad\Longleftrightarrow\quad
 p\le\frac{d-2}{2(d-1)}.
\end{equation}

\paragraph{The case $d\ge4$.}
The last bound in \eqref{eq:centralratio} follows from $p<1/3$.
Lemma~\ref{lem:reflection} therefore gives
$\Prb[X=r+1+u]\ge\Prb[X=r-d-u]$ for every pair in
\eqref{eq:pairedindices}. Summation yields
$\Prb[X\ge r+1]\ge\Prb[X\le s]$. As $q\ge p$, this proves
\eqref{eq:endpoint}.

\paragraph{The case $d=3$.}
Now $r\ge3$, $s=r-3$ and $c=r-1/2$. Full domination from
\eqref{eq:centralratio} is available only for $p\le1/4$.
We instead prove that each upper mass is greater than half its
paired lower mass. Put $z=n-r+3$. Then $p=r/(r+z)<1/3$ gives
$z\ge2r$, and
\begin{equation}\label{eq:halfbase}
 \phi_c=\frac r{r-1/2}\left(1-\frac3{2z}\right)
 \ge\frac{4r-3}{4r-2}=1-\frac1{4r-2}.
\end{equation}
If $\phi_c\ge1$, full domination already suffices. Otherwise the
exponents in \eqref{eq:reflection} satisfy
$j-i=4+2u\le2r-2$. With $m=4r-2\ge10$, the ratio is at least
\[
 \phi_c^{\,2r-2}
 \ge(1-1/m)^{(m-2)/2}
 \ge\exp\!\left(-\frac{m-2}{2(m-1)}\right)
 >e^{-1/2}>\frac12.
\]
Here $\log(1-y)\ge-y/(1-y)$ for $0<y<1$, by integrating
$1/(1-y)$, and $e^{-1/2}>1/2$ follows from $\log2>1/2$.
Thus $\Prb[X\ge r+1]\ge\tfrac12\Prb[X\le s]$. Finally
$q\ge2p$ implies \eqref{eq:endpoint}. Here $q\ge2p$ is a convenient
sufficient estimate: the displayed comparison is stronger than a
factor of $1/2$, so no sharpness of this step is asserted. The
class-wide interval restriction is sharp by the equal-weight
counterexamples in Corollary~\ref{cor:range}.

All cases are now covered. This proves
Proposition~\ref{prop:endpoint} and hence Theorem~\ref{thm:main}.

\appendix
\section{The finite equal-weight checks}\label{app:small}

The cases left by Lemma~\ref{lem:equal} are
$2\le k\le8$ and $3k+1\le N\le4k-1$.
For each pair define the integer
\[
 A_{N,k}=\sum_{j=k+1}^{N}\binom Nj k^j(N-k)^{N-j}-kN^{N-1}.
\]
Then $A_{N,k}/N^N=\Prb[\Bin(N,k/N)>k]-k/N$.
The following certified lower bounds are exact: in each row,
$1000A_{N,k}\ge cN^N$ for every indicated $N$.
\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule
$k$ & $N$ & $c$ \\
\midrule
2 & 7 & 35\\
3 & 10--11 & 50\\
4 & 13--15 & 61\\
5 & 16--19 & 69\\
6 & 19--23 & 75\\
7 & 22--27 & 81\\
8 & 25--31 & 85\\
\bottomrule
\end{tabular}
\end{center}
These are 28 elementary integer computations, supplied in the support
with a transparent checker and exact outputs. They are finite premises
of the equal-weight proof. The much larger endpoint and reflection
tests in the support are diagnostics for the analytic argument and
are not substitutes for its universally quantified proof.

\section{Scope, further extensions, and assurance}

\paragraph{Scope and further directions.}
Theorem~\ref{thm:main} covers any finite number of equal ordinary
weights and one arbitrary exceptional weight, including a zero
exceptional weight. It leaves the general Milojevi\'c--Sudakov
conjecture open. Several exceptional coordinates introduce a
different convolution; the binomial reflection argument here does
not provide a theorem for that larger class. No such extension or
uniform positive surplus is claimed.

\paragraph{Research standard, status and verification.}
Under AIM-R v2.6 Accepted~\cite{aimr}, the main theorem retains
candidate status. The text gives a conventional proof, and the 28
finite inputs in Appendix~\ref{app:small} were checked exactly.
An independent implementation found no violation in all 64,473 endpoint
triples through $n=130$, with additional reflected-mass diagnostics.
These finite tests do not establish the infinite parameter range.
The Verification and Reproducibility Report records participating AI
examination and component coverage. No formal proof or qualified-human
mathematical examination is recorded; established status has not been earned.

\paragraph{AI assistance and actual human assessment.}
Claude (Anthropic) and OpenAI Codex assisted with proof development,
checking, literature assessment and exposition. Claude provided
adversarial AI review of R1; the support records its scope and affected
R2 checks. Robert Barritz directed the research and retains publication
and correction responsibility. No human technical examination is claimed.

\paragraph{Tools and computational resources.}
The finite checks use Python integer and rational arithmetic and its
standard library; no solver, accelerator, network or AI service is
needed. LaTeX produces the PDF. The report records versions, measured
runtimes and exact identities.

\paragraph{Reproducibility and supporting material.}
The accompanying \suppfile{one_pivot_support_v1.zip} contains
\suppfile{README.md}, the Public Research Assurance Record,
{\small\suppfile{VERIFICATION_AND_REPRODUCIBILITY_REPORT.md}}, the dependency
matrix, source records, code and exact outputs. The guide separates
integrity inspection, the 28 finite proof inputs and full diagnostic
replay. The manifest binds this manuscript and its source to the records.

\paragraph{Reuse and declarations.}
Original material is offered under CC0 1.0 Universal. The support rights
map preserves third-party rights, attribution and redistribution limits.

\paragraph{Corrections.}
Reports may be submitted at
\href{https://tally.so/r/XxVr7O}{\texttt{https://tally.so/r/XxVr7O}},
identifying the edition and affected statement. Released editions
will be preserved and substantive corrections linked to the versions
they affect. The supporting Control Sheet records the AIM-R response
process and responsibility.

\end{document}